\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage[a4paper,left=28mm,right=28mm,top=25.5mm,bottom=26mm,
            headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{microtype,booktabs,xcolor,fancyhdr,enumitem,tikz}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{143547}
\definecolor{accent}{HTML}{155958}
\colorlet{teal}{accent}
\newcommand{\paperauthor}{Luca Pezzullo}
\newcommand{\paperaffiliation}{University of Padova, Italy}
\newcommand{\paperemail}{luca.pezzullo@unipd.it}
\newcommand{\paperdate}{18 December 2026}
\date{\paperdate}
\author{\paperauthor\\\paperaffiliation\\\href{mailto:\paperemail}{\paperemail}}
\hypersetup{pdfauthor={\paperauthor},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=accent,
  pdftitle={Ground relations and degree profiles for intervals in cancellative graded magmas},
  pdfsubject={Divisibility intervals, minimal presentations and degree growth on grids},
  pdfkeywords={Commutative magmas, ground congruences, finite posets, entropy, stability},
  pdflang={en-GB},pdfdisplaydoctitle=true}
\setlist[enumerate]{leftmargin=1.65em,itemsep=.25em,topsep=.35em}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\cov}{\mathrel{\lessdot}}
\newcommand{\G}{G_{p,q}}
\newcommand{\U}{\mathcal H}
\newcommand{\KL}{\operatorname{D}_2}
\title{Ground relations and degree profiles for intervals in cancellative graded magmas}
\begin{document}
\renewcommand{\refname}{References}
\renewcommand{\figurename}{Figure}
\renewcommand{\proofname}{Proof}
\thispagestyle{plain}
\begingroup\centering
  {\fontsize{18.1}{21.6}\selectfont\bfseries Ground relations and degree profiles for\\intervals in cancellative graded magmas\par}
  \vspace{.52em}
  {\large\paperauthor\par}
  \vspace{.18em}
  {\small\textit{\paperaffiliation}\enspace\textperiodcentered\enspace
    \href{mailto:\paperemail}{\paperemail}\par}
  \vspace{.36em}
  {\small\paperdate\par}
\endgroup
\begin{quotation}\small

\noindent\textit{Preface on the use of AI.}\enspace This work was developed with extensive use of
OpenAI ChatGPT (Sol 5.6, Sol 6.2, Astra 6.2 and Astra 6.3). The models contributed to the mathematical constructions, the development and internal checking of the proofs, the design of finite checks, and the drafting, translation and revision of the manuscript.
\par\medskip
\noindent\textbf{Abstract.}\enspace Which finite orders occur as full divisibility intervals in a commutative cancellative magma with one generator and a positive additive grading? We realize every finite bounded poset and express the minimum number of ground relations through weighted matchings of its lower covers. With the number of relations bounded, an integer relaxation estimates the minimum degree of the top. We determine its worst multiplicative loss up to an additive constant in terms of the maximum cover degree. On a square grid of side $n$ with at most $k$ relations, the minimum degree is within constant factors of $4^{n-\sqrt{k}}b\min(1,b/\sqrt n)$, where $b=1+\sqrt{k}$. We prove a uniform rectangular version, a stability estimate for the location of separated cells, and sharp pointwise bounds on logarithmic degrees. At a common top degree within a constant factor of the minimum, lateral degrees can differ exponentially even with the same pairing.
\end{quotation}

\section{Introduction}

How much can a single equation reduce the degree needed to realize an order? Suppose two elements of degrees $s$ and $t$ must both occur as immediate factors of a new element. Multiplying them costs no relation and forces degree $s+t$. Giving them different partners and identifying the two products costs one relation. It can reduce the required degree to little more than $\max(s,t)$. Repeating this choice at the vertices of a poset raises two questions. Which local choices can coexist in one cancellative algebra? Where should the relations be spent?

We work with a commutative magma $M$ with no associativity assumption. It is generated by $a$, is cancellative ($xy=xz$ implies $y=z$), and admits a degree
\[
 |a|=1,\qquad |xy|=|x|+|y|,\qquad |x|\in\Z_{>0}.
\]
Order $M$ by the reflexive transitive closure of $x\le xy$. This is a partial order since each proper step increases degree. Equivalently, $x\le y$ when some term for $y$ contains a subterm representing $x$. We count equations between closed terms in $a$, modulo commutativity. Cancellation is a property of the resulting quotient. Congruences here use ordinary equational generation. In particular we impose commutativity from the outset and take the least congruence containing the ground equations, without a cancellation inference. We count only presentations whose quotient is cancellative.

Let $P$ be a nonempty finite poset with least and greatest elements $o,t$. A realization identifies $P$ with the entire interval $[x_o,x_t]$ in $M$. Write $\rho(P)$ for the least possible number of defining relations of the ambient magma, and $g_k(P)$ for the minimum of $|x_t|$ over all realizations using at most $k$ relations. An empty minimum is infinite. We include the one-point interval.

\paragraph{Main results.}
We count ground relations with no variables. All budgets $k$ are nonnegative integers. Theorem~\ref{t:cost} gives an exact formula for $\rho(P)$. It also compares $g_k(P)$ to an integer optimization problem. Proposition~\ref{p:list} characterizes exact feasibility at the proposed degrees. Theorem~\ref{t:loss} determines the worst loss of this comparison to within a bounded additive error. Theorems~\ref{t:rectangle} and~\ref{t:shape} address a different scale. They locate the costly choices within a grid and quantify the resulting degree. For the square $G_{n,n}=\{0,\ldots,n\}^2$, put $b=1+\sqrt k$. Uniformly for $0\le k\le n^2$ we obtain
\begin{equation}\label{square}
 g_k(G_{n,n})\asymp 4^{n-\sqrt k}\,b\min(1,b/\sqrt n).
\end{equation}
For $1\le k\le n$ the ratio $g_0/g_k$ is of order $4^{\sqrt k}/(1+k)$. The formula also covers the transition to linear growth at the other end.

What does a near-minimal top determine about the rest of the interval? Theorem~\ref{t:profile} gives two entropy envelopes and realizes both using the same paired cells. For example, take $n$ even and $k=n^2/4$. The degree at the center is $2^{n/2+o(n)}$ in every constant-factor minimizer. At $(n,0)$ one can obtain polynomial degree or degree $2^{n+o(n)}$. For $n\ge6$ Corollary~\ref{c:exponential} gives at least $2^n+1$ possible degrees there with one pairing and one common top degree. Figure~1 identifies the regions where the leading rate is forced. At a different scale, Proposition~\ref{ex:two} gives a complete example at the \emph{exact} optimum. Two relations on $G_{2,3}$ give minimum top degree 17, with precisely five possible profiles.

\paragraph{Outline.}
The counting argument is local, but its converse requires a global multiplication table. For grids this reduces the degree problem to a choice between two recursions. One adds the predecessor values, the other takes their maximum plus one. The lower bound averages log increments over translated lattice paths. Keeping the error terms in that bound leads to a stability estimate via discrete summation by parts. A shorter local path bound then controls degrees away from the top.

\paragraph{Context.}
A bounded poset $P$ already occurs in a divisibility order by the interval-monoid construction of Dehornoy and Wehrung \cite[Lemma 3.4]{DW}. In their monoid the left divisors of $[o,t]$ are $[o,x]$ for $x\in P$, with $[o,o]$ the identity. Left divisibility among these elements recovers the order of $P$. Here we impose commutativity, cancellation, a single generator and a positive additive degree, with associativity left free. We also minimize the costs of such a realization.

Positive additive gradings on magmas appear explicitly in Card\'o \cite[Section 4]{Cardo}, in connection with unique decomposition and freeness. Kozen \cite{Kozen} relates finitely generated congruences on ground terms to finite partial automata. A related count for free nonassociative algebras over a field is the Hilbert-series correction for homogeneous relations in Drensky and Holtkamp \cite[Theorem 3.9]{DH}. In numerical semigroups, minimal presentation sizes can be counted using the connected components of a graph of factorizations \cite[Section 2]{EHO}. For the magmas here, rewriting strictly inside a term preserves its top decomposition in values, and all representatives with that decomposition are connected using lower-degree relations. Our cost counts competing decompositions into \emph{values} directly in a commutative magma. Requiring the entire interval excludes unintended intermediate values. We give the construction and the counting argument explicitly.

\section{From ground equations to weighted pairings}

A root of $y$ is an unordered pair of factors with product $y$, allowing a repeated factor. Let $r_y$ be its number of roots. In a cancellative commutative magma, distinct roots of the same element have disjoint supports.

\begin{lem}\label{l:cost}
The minimum number of ground equations presenting $M$ on $a$ equals
$\sum_y (r_y-1)_+$, with the value infinity allowed.
\end{lem}
\begin{proof}
Each degree contains only finitely many values, as there are finitely many binary terms with a given number of leaves. For each reducible $y$, make a graph on its roots. A relation with value $y$ joins the roots obtained by evaluating the two children on each side. Every subterm replacement strictly below the top preserves the root in values. A replacement at the top follows an edge. Since every two terms for $y$ must be equivalent, the graph is connected. The generator is irreducible, so no relation with just one reducible side occurs.

Conversely, fix a term for every value. At each $y$ connect its roots by a tree and use the fixed child representatives for the equations on its edges. Induction on degree allows the children to be changed to these representatives. Any path in the tree can then be followed. This proves sufficiency.
\end{proof}

We will prescribe finite multiplication tables. Each unordered input pair must have a unique output, different roots of the same output must have disjoint supports, and the degrees must add. Every symbol other than $a$ must have a defining root. Process all missing pairs in order of total degree, giving each pair its own new value. The completion is generated by $a$, is cancellative and creates no new root of an old value. This procedure is well founded because both inputs have smaller degree than the output. A product with a new factor has a new value, so a path leaving the table cannot return to it. By Lemma~\ref{l:cost}, completion adds no relation cost.

\subsection{The optimization problem}

Write $x\cov y$ when $y$ covers $x$. Let $D_y=\{x:x\cov y\}$ for the lower covers of $y$, and $e(P)=\sum_y |D_y|$. A pairing chooses a matching on each $D_y$. No unordered pair may be chosen at two outputs. Call the pairing admissible if there are strictly order-preserving positive integer weights $w_x$ such that
\[
                      w_y=w_x+w_z
 \quad\text{for every pair }\{x,z\}\text{ chosen at }y.
\]
Write $p_y$ for the number of pairs at $y$, set $p=\sum p_y$, and put
\[
 c=e(P)-|P|+1-p,\qquad
 \nu(P)=\max_{\rm admissible}p,\qquad
 v_k(P)=\min_{\substack{\text{pairing and weights}\\c\le k}}w_t .
\]
In the minimum defining $v_k$ only admissible pairings and their witnessing weights are used. The constraints are finite. For admissibility alone, real feasibility is equivalent to integer feasibility. Strict inequalities may be scaled to unit gaps, then rational feasibility and clearing denominators suffice.

Let $D(P)$ be the largest of the numbers of lower and upper covers at any one vertex. Let $u_j$ be the number of unordered full binary trees with $j$ leaves. Put
\[
                  L(D)=\min\{\ell:u_\ell\ge D+1\}.
\]
These integers are finite. Indeed, a root allows $\lfloor j/2\rfloor$ unordered splits of $j$ leaves into positive sizes. Attaching a leaf shows that $u_j$ is nondecreasing.

\begin{thm}\label{t:cost}
Every finite bounded poset has a realization. More precisely,
\[
 \rho(P)=e(P)-|P|+1-\nu(P),\qquad
 v_k(P)\le g_k(P)\le L(D(P))\,v_k(P)\quad(k\ge \rho(P)).
\]
For every admissible pairing and weight vector the upper construction realizes that pairing, uses exactly $c$ relations and gives degrees $L(D(P))\,w_x$.
\end{thm}
\begin{proof}
A cover in a full interval must be a single multiplication step. Each cover factor at $y$ belongs to exactly one root at $y$ by cancellation. Record the roots joining two distinct lower covers. The other lower covers each require a different root. There are at least $|D_y|-p_y$ roots for $y\ne o$. Actual degrees are feasible weights and the same input pair cannot have different products. Since $|D_y|-p_y\ge1$ for $y\ne o$, summing the root excesses over these vertices gives at least $c$. Lemma~\ref{l:cost} proves both lower bounds.

For the converse, leave an edge $x\cov y$ unpaired if $x$ is unmatched at $y$. Split each vertex into a tail copy and a head copy. The unpaired edges form a bipartite graph of maximum degree at most $D=D(P)$. Its edges can be colored with $D$ colors. Indeed, add edges, allowing multiplicities, to make the two equally sized parts $D$-regular. Hall's condition follows by counting edges. Remove a perfect matching and repeat.

Let $\ell=L(D)$. Choose $D+1$ distinct free commutative terms $T_0,\ldots,T_D$ of degree $\ell$. Denote by $T_i[s]$ the result of adjoining $s-\ell$ successive leaves above $T_i$, for $s\ge\ell$. The bottom is $B=T_0[\ell w_o]$. For every unpaired edge of color $i$ and weight gap $d$ take as auxiliary factor $T_i[\ell d]$. No such term contains $B$, since its unique subtree of degree $\ell$ is $T_i$ when $\ell>1$. The case $D=0$ has no edges.

Include $B$, the auxiliaries and all their subterms, using their free products. Take fresh symbols $x_y$ for $y\ne o$, and $x_o=B$. For a matched pair prescribe the product of the two lower covers. For an unmatched cover prescribe its product with its auxiliary. All prescribed products have the required degree. Free roots cannot duplicate these prescriptions, since no free root used in the table has $B$ as a child. Paired roots are distinct by hypothesis. Unpaired roots at a common tail use different colors. At a common head the colors separate the auxiliary factors and the matching separates all cover factors. Thus the table satisfies the three conditions for completion.

An upward path from $B$ stays among representatives until it leaves the table. Within them the edges are exactly the covers of $P$. All auxiliary terms avoid $B$, so the interval is exact. Each nonminimal representative has precisely $|D_y|-p_y$ roots, and every other reducible value has one. This proves the claimed cost. The empty pairing is always admissible.
\end{proof}

\begin{cor}\label{c:lattice}
If $P$ is a finite ranked lattice, then
$\rho(P)=\sum_{y\ne o}(\lceil |D_y|/2\rceil-1)$.
\end{cor}
\begin{proof}
Two distinct lower covers of $y$ have join $y$. Thus no pair is reused. The weights $2^{\rank(x)}$ make every local matching admissible.
\end{proof}

\begin{ex}[Why the weights matter]\label{ex:weights}
Start with two chains $o<a_1<a_2<a_3$ and $o<b_1<b_2<b_3$. For $v=a,b$ add two incomparable points covering $v_3$ and covered by $v_4$. Add $U_i$ covering $a_i,b_i$ for $1\le i\le4$ and a top covering the four $U_i$. Take only the indicated covers. The local count suggests one equation. It would require every binary matching and two pairs at the top. But $w(U_i)$ would be strictly increasing and $w(U_4)>2w(U_3)$, ruling out equality between the two pair sums. Two equations suffice. Keep all binary matchings and pair $U_3,U_4$ at the top. For example take bottom weight 1, chain weights $2,3,4$, fork weights 5 and $w(v_4)=10$. All remaining weights are forced by the prescribed sums.
\end{ex}

\subsection{Which degree assignments are realized exactly?}

The scaling in Theorem~\ref{t:cost} is convenient for asymptotics. A different test decides feasibility at the given degrees. It also explains why the weights alone can underestimate the cost in degree.

Fix a pairing as in Section 2 and feasible weights $w$, and put $h=w_o$. At each paired root keep its prescribed product. For an unmatched cover $x\cov y$ the partner must have degree $j=w_y-w_x$. Give the edge a list consisting of
\begin{itemize}
\item the representatives $z<y$ of weight $j$ other than the members of $D_y\setminus\{x\}$, allowing $z=x$,
\item a common palette of $\min(D,c_j)$ external symbols of degree $j$, disjoint from all representatives and from other palettes, where $D=D(P)$.
\end{itemize}
Here $c_j$ counts free trees with $j$ leaves avoiding one fixed tree $B$ of size $h$ as a subtree. It is independent of the shape of $B$. Indeed, setting $C(z)=\sum_{j\ge1}c_jz^j$, one has
\begin{equation}\label{avoid}
                     C(z)=z-z^h+\tfrac12(C(z)^2+C(z^2)).
\end{equation}
An unordered pair of avoiding trees contributes at the root, with the single forbidden tree subtracted. This also covers $h=1$, when the forbidden term is the generator.

\begin{prop}\label{p:list}
The given degrees and pairing occur in a full interval if and only if one can choose one symbol from each list subject to the following conditions.
\begin{enumerate}
\item Distinct unmatched edges with the same tail or the same head have different selected symbols.
\item No unordered input pair is assigned to different outputs, including the prescribed paired roots.
\end{enumerate}
When feasible, the minimum relation count for this prescription is $c$. If $P$ is a lattice the second condition is automatic.
\end{prop}
\begin{proof}
In any realization take a term $B$ for the bottom. A partner above or equal to the bottom lies in the interval. Any other partner has a term avoiding $B$. Equal-tail conflicts violate functionality and equal-head conflicts violate cancellation. Choose one such term per distinct external value. When there are fewer than $D$ avoiding terms, use these choices directly. At each degree with at least $D$ avoiding terms, the edges using external partners can be recolored with $D$ colors by the bipartite argument of Theorem~\ref{t:cost}. They cannot create a reversed pair since an external symbol is never a tail.

Conversely, represent the external symbols by distinct avoiding terms of the assigned degrees. Use the free subtables of $B$ and of these terms, together with fresh representatives for all vertices except the bottom. Prescribe the indicated products. All subterms of the chosen external terms avoid $B$, and no free root has the bottom as a child. The lists exclude conflicts with paired roots at a head. The two conditions give a functional table with disjoint root supports at each output. Following factors downward from the top leads only to smaller representatives or to free terms not containing $B$. The same completion as before gives the full interval and the exact cost.

For the last assertion only pairs of representatives can be reversed. If $x\cov y$ has partner $z<y$ incomparable with $x$, then $y=x\vee z$, unique. If $z<x$, an output containing both cannot cover $z$. The case $x<z<y$ is impossible, and for $x=z$ there is no distinct orientation. This proves the assertion.
\end{proof}

\begin{cor}\label{c:cert}
For a finite bounded poset with binary integers $k,t_0$, the decision problem $g_k(P)\le t_0$ belongs to $\mathrm{NP}$. On a product of two chains, feasibility for a \emph{given} pairing and degree assignment is decidable in polynomial time.
\end{cor}
\begin{proof}
For $D=0$ the interval is a singleton. For $D\ge1$ the palettes have polynomial descriptions even with degrees in binary. If $h=1$ all are empty, and for $h=2$ only the generator avoids $B$. For $h\ge3$ choose $B$ to be the comb obtained by adjoining leaves one at a time. Start at $(aa)(aa)$ and at each stage adjoin either two successive leaves or one cherry $aa$. The two choices are distinguished by the root and encode one bit at the cost of two leaves. These terms avoid $a(aa)$ and thus $B$. Further single leaves preserve avoidance. Hence $c_j\ge D$ for $j\ge4+2\lceil\log_2 D\rceil$. Below this threshold use \eqref{avoid}. The counts have $O(j)$ bits since plane binary trees with $j$ leaves already number fewer than $4^j$. Comparing $h$ with this threshold needs only its binary representation. The pairing, weights bounded by $t_0$ and list choices form a polynomial certificate.

In a grid the bipartite cover graph between consecutive ranks is a path, as seen by interleaving the two ranks in order of first coordinate. Deleting the paired edges leaves disjoint paths. Along each path retain at a step the list entries different from at least one reachable preceding entry. At the first edge retain the entire list. An empty set signals failure. By Proposition~\ref{p:list} the ranks can be tested independently.
\end{proof}

\section{The sharp loss of the integer relaxation}

Put
\[
 \Gamma(D)=\sup\left\{g_k(P)/v_k(P):D(P)\le D,\ k\ge\rho(P)\right\},
 \qquad
 \ell(D)=\min\{j:\textstyle\sum_{i=1}^j u_i\ge D\}.
\]
The supremum ranges over finite bounded posets.

\begin{thm}\label{t:loss}
For $D\ge2$,
\[
 \ell(D)\le \Gamma(D)\le L(D).
\]
In particular, writing $\alpha=2.48325\ldots$ for the exponential growth constant of the trees, one has
\[
       \Gamma(D)=\log_\alpha D+\tfrac32\log_\alpha\log_\alpha D+O(1)
                  \qquad(D\to\infty).
\]
\end{thm}
\begin{proof}
The upper bound follows from Theorem~\ref{t:cost} and monotonicity of $L$. Take $h$ antichain levels of size $D$ between a bottom and a top, with all possible covers between consecutive levels. Allow the cost of the empty pairing. Then $v_k=h+2$, by longest-chain length and the successive integer ranks starting at 1.

Start at the bottom. At each of the next $h$ steps the current vertex has $D$ distinct upper covers. They require $D$ different partners. Every partner of degree $j$ is represented by some free term of degree $j$, so fewer than $D$ partners have degree below $\ell(D)$. Choose a cover whose increment is at least $\ell(D)$. Including the last step to the top gives $g_k\ge 2+h\ell(D)$. Let $h$ tend to infinity.

By the classical tree estimate in Broutin and Flajolet \cite[Lemma 1]{BF},
$u_j\sim c\alpha^j j^{-3/2}$ with $c>0$. Hence $\sum_{i\le j}u_i\asymp u_j$ by geometric comparison. Taking logarithms at the first crossing of either threshold gives $j\log\alpha=\log D+\tfrac32\log j+O(1)$, first yielding $j\asymp\log D$ and then the stated expansion.
\end{proof}

The dependence on local degree is therefore necessary even when all restrictions on the relation count have been relaxed. For grids the cover degree is bounded by two. This allows a uniform analysis of the entire budget range.

\section{A uniform law for rectangular intervals}\label{sec:rect}

Let $\G=\{0,\ldots,p\}\times\{0,\ldots,q\}$ with the product order, $p,q\ge1$. A cell $(i,j)$ is called internal if $i,j\ge1$. At an internal cell the two lower covers can be paired at no cost. Leaving them separate requires at least one relation, and one suffices in the construction. Any subset $S$ of internal cells can serve as the separated cells. Indeed, the pairs determine their joins and the smallest weights for this choice are
\begin{equation}\label{pascal}
 v_{i0}=1+i,\quad v_{0j}=1+j,\qquad
 v_{ij}=\begin{cases}
  v_{i-1,j}+v_{i,j-1} &(i,j)\notin S,\\
  1+\max(v_{i-1,j},v_{i,j-1}) &(i,j)\in S .
 \end{cases}
\end{equation}
The recursion for internal cells is monotone, so $v_k(\G)=\min_{|S|\le k}v_{pq}$. For an actual realization, its degrees satisfy the first rule with equality and the second as a lower bound. Free choices of auxiliary terms can impose extra constraints. Theorem~\ref{t:cost} bounds their effect on the scale of $g_k$.

\subsection{An exact endpoint and a small grid}

Write $d_{ij}$ for the actual degrees. Two different upper covers of the bottom require different partners. If the bottom were $a$, every partner would belong to the interval and a cover of $a$ could only be $aa$. Therefore $d_{00}\ge2$. Only the generator has degree one, so
\begin{equation}\label{axisstart}
            (d_{01},d_{10})\ge(3,4)\quad\text{or}\quad
            (d_{01},d_{10})\ge(4,3)
\end{equation}
in the coordinatewise order. This elementary constraint already changes the optimum.

\begin{prop}\label{p:freegrid}
For $p,q\ge1$ put $N=p+q$. Then
\[
 g_0(\G)=2\binom Np+\binom N{p+1}+\binom N{q+1}
                   +\min\left\{\binom{N-1}p,\binom{N-1}q\right\}.
\]
\end{prop}
\begin{proof}
With no equations every internal cell is paired. With axis values $2+i$ and $2+j$, Pascal's rule gives the first three summands, by checking the boundary values and the recurrence. Raising the whole positive $i$-axis by one contributes $\binom{N-1}q$ at the top. Indeed, expand the recurrence backwards until the first axis is hit. Equivalently, count forward paths from the origin whose first step is horizontal. The analogous contribution of the positive $j$-axis is $\binom{N-1}p$. The two choices in \eqref{axisstart} and strict increase give the lower bound.

For equality, take $B=aa$ as bottom. Begin the raised axis at $BB$ and the other at $Ba$. Continue each axis by adjoining a leaf, then multiply the two predecessors at each internal cell. The two initial products differ. No pair is reused, since each internal pair has a unique join and its factors are incomparable, whereas all axis products involve $a$ or the square of $B$. The table construction of Section~2 gives the interval with no relation.
\end{proof}

\begin{prop}\label{ex:two}
One has $g_2(G_{2,3})=17$. There are exactly five degree profiles at this minimum, all with the same pairing. With $i$ indexing rows and $j$ indexing columns, they are
\[
 \begin{pmatrix}
 2&3&4&5\\
 4&7&11&16\\
 u&7+u&v&17
 \end{pmatrix},
 \qquad
 (u,v)\in\{(5,13),(5,14),(5,15),(6,14),(6,15)\}.
\]
\end{prop}
\begin{proof}
List the six internal cells in row order as $A,B,C,D,E,F$. For either starting pair in \eqref{axisstart}, continue the axes by increments of one. Use the two internal rules in \eqref{pascal} with exactly two separated cells. The resulting lower bounds are grouped below by the first separated cell. Within a group the second cell runs through all later letters in order.
\begin{center}\small
\begin{tabular}{@{}ccll@{}}\toprule
First & Second & Start $(3,4)$ & Start $(4,3)$\\\midrule
$A$ & $B,C,D,E,F$ & $27,29,29,25,20$ & $27,30,32,27,20$\\
$B$ & $C,D,E,F$ & $29,29,26,21$ & $28,30,26,20$\\
$C$ & $D,E,F$ & $31,25,24$ & $33,26,24$\\
$D$ & $E,F$ & $28,20$ & $31,21$\\
$E$ & $F$ & $17$ & $19$\\\bottomrule
\end{tabular}
\end{center}
For instance the last line uses $1+\max(d_{12},d_{21})$ at $E$ and $1+\max(d_{13},d_{22})$ at $F$ in the lower-bound recursion. Both rules are monotone, and changing a sum to the maximum plus one cannot increase a positive integer weight. Any set of fewer than two separations can be extended to a two-element set other than $\{E,F\}$. Thus the only possible equality case has $S=\{E,F\}$ and the first orientation.

In that case $d_{13}=d_{10}+d_{01}+d_{02}+d_{03}\ge4+3+4+5=16$. Equality is forced by $d_{23}=17$, so the bottom and both initial axes up to these entries are fixed. If $v=16$, both covers at $F$ would need the unique partner $a$, contrary to cancellation. Hence $u\ge5$ and $u+8\le v\le15$. The value $u=7$ would require the degree-three partner $a(aa)$ of the vertex $(1,0)$. That partner already represents $(0,1)$, which is not below $(2,0)$. This leaves the five displayed choices.

To realize them let $P_1=a$, $P_2=aa$, $P_3=P_2a$, $P_4=P_3a$. These last three elements start the first row, completed by $P_4a$. Set $x_{10}=P_2P_2$ and $x_{20}=x_{10}P_{u-4}$. Use paired products at $A,B,C,D$. At the last two cells use precisely the following identifications.
\[
       x_{22}=x_{12}P_{v-11}=x_{21}P_{v-7-u},\qquad
       x_{23}=x_{13}P_1=x_{22}P_{17-v}.
\]
All indices lie between 1 and 4. At each of the last two heads the partners are distinct and avoid both covers. Every partner other than $a$ lies below the intended output. The lattice case of Proposition~\ref{p:list} therefore applies and the cost is two.
\end{proof}

\subsection{The rectangular estimate}
Assume henceforth that $p\ge q$, interchanging coordinates if necessary.

All logarithms in the rest of the paper are in base two unless written $\ln$. Put $h(s)=-s\log s-(1-s)\log(1-s)$ with the continuous endpoint convention and
\[
  \U(u,v)=(u+v)h(u/(u+v)),\qquad \U(0,0)=0,\qquad
  \Psi=\max_{\substack{xy=k\\0\le x\le p,\;0\le y\le q}}
                     \U(p-x,q-y).
\]
Here $x,y$ are real. We use $X\ll_A Y$ for $X\le C_A Y$ with a constant depending only on $A$, and $\asymp_A$ for the two-sided estimate. In the remainder of the paper the letters $a,d$ used together will denote slope parameters, distinct from the magma generator. In particular $\Psi=\U(p,q)$ at $k=0$ and $\Psi=0$ at $k=pq$.

\begin{thm}\label{t:rectangle}
Fix $A\ge1$. For all $1\le q\le p\le Aq$ and integers $0\le k\le pq$, with $b=1+\sqrt k$,
\begin{equation}\label{eq:main}
                 g_k(\G)\asymp_A 2^\Psi b\min(1,b/\sqrt q).
\end{equation}
The comparison constants depend only on $A$.
\end{thm}

For $k=0$, apply Stirling's formula to Proposition~\ref{p:freegrid}. Each binomial coefficient there is at most a constant times $\binom{p+q}{p}$ under the aspect-ratio bound. At $k=pq$ all cells can be separated and $v_k=1+p+q$. From now on assume $0<k<pq$.

\subsection{The optimal intercepts}
Write $N=p+q$. At the unique maximizer put
\[
 \sigma=\frac{p-x}{N-x-y},\qquad
 a=-\log\sigma,\quad d=-\log(1-\sigma),\quad
 L=ax=dy,\quad T=ap+dq.
\]
To see uniqueness, set $y=k/x$. The objective vanishes at both ends and is positive in between. Its derivative in the interior is $-a+dy/x$ with $a,d$ evaluated at the current point. As $x$ increases, $\sigma$ decreases strictly, so $a$ increases while $dy/x$ decreases. This proves the claimed identity and $\Psi=T-2L$.

The ratio $p/q$ is a convex combination of $\sigma/(1-\sigma)$ and $d/a$ with weights $(q-y)/q,y/q$. Both functions increase from zero to infinity and equal one at $1/2$. Consequently $1/2\le\sigma\le1-\eps_A$ for some $\eps_A>0$. We will use
\begin{equation}\label{scales}
 a,d\asymp_A 1,\qquad
 x,y,L,W\asymp_A\sqrt k,\quad W=(1-\sigma)x+\sigma y,\qquad
 q\asymp_A \Psi+b .
\end{equation}
The last comparison follows by writing $N=(N-x-y)+x+y$. For $p=q=n$ symmetry gives $x=y=\sqrt k$, yielding \eqref{square}.

\subsection{Upper bound by a band of paired cells}
At height $r=ai+dj$ pair all internal cells with
$L\le r\le T-L+a+d$ and separate the rest. The unit squares with northeast corners at the separated cells lie in two triangles of total area $xy=k$. Their interiors are disjoint, so the budget is respected. Below $L$ one has $v_{ij}=1+i+j$.

Set $u_{ij}=2^{L-r}v_{ij}$ in the band and at the stopping points used below. There
\[
                   u_{ij}=\sigma u_{i-1,j}+(1-\sigma)u_{i,j-1}
\]
at every internal paired cell. Read this as a walk with independent steps to the left or down, stopped on the axes or below $L$. Its expected terminal value is $u_{ij}$. Below $L$ the possible stops have $r\ge L-\max(a,d)$. There are $O_A(b)$ such points, each with value $O_A(b)$. On the axes at height $L+w$ for $w\ge0$, the values are $O_A((b+w)2^{-w})$ with sum $O_A(b)$. Thus $u_{ij}=O_A(b)$.

Starting at height $L+z$, any stop at height at most $L+z/2$ requires at least $z/(2\max(a,d))$ steps. The endpoint determines the exact number of steps. The probability of stopping at a given such point is at most the unrestricted binomial point probability, hence $O_A((1+z)^{-1/2})$ by Stirling's formula. The total of the possible terminal values is $O_A(b^2)$. The remaining stops are axial, with maximum value $O_A((b+z)2^{-z/2})$. Combining the estimates gives
\[
                   u_{ij}\ll_A b\min(1,b/\sqrt{1+z}).
\]
Both $2^z$ and $2^z/\sqrt{1+z}$ increase for $z\ge0$, and $z\le\Psi+a+d$. Above the band a descent tracing the larger predecessor adds at most $O_A(b)$ unit increments, since each step reduces $r$ by at least $\min(a,d)$. This also applies along the axes. Together with \eqref{scales} and Theorem~\ref{t:cost} this proves the upper bound. In the last comparison one uses
$\max(b,\sqrt{1+\Psi})\asymp_A\max(b,\sqrt q)$.

\section{The matching lower bound}\label{sec:lower}

The challenge is to recover both the exponential factor and the change in the prefactor when $k$ is of order $q$. We average over monotone paths with fixed numbers of each step. An independent translation spreads the cost of a separated cell across a whole interval of possible paths.

\subsection{A translated random path}
Let $H=\lfloor\sigma N\rfloor$, $V=N-H$, $\lambda=H/N$ and $B=\lceil W\rceil$. Take a uniformly random word with $H$ horizontal and $V$ vertical steps. Independently take a uniform integer $c$ in
\[
                   C=\{-\lfloor\sigma y\rfloor,\ldots,
                         -\lfloor\sigma y\rfloor+B-1\}.
\]
Let $I_t$ be the number of horizontal steps among the first $t$ and set $Y_t=I_t+c$. The location after $t$ steps is $(Y_t,t-Y_t)$. The times of arrival in $[1,p]\times[1,q]$ are consecutive if present at all. The predecessor at first entry is on an axis. A word can miss the rectangle entirely. Both $\lambda$ and $1-\lambda$ are bounded below in terms of $A$ by \eqref{scales} and $N\ge2$. For the endpoints $c_-,c_+$ of $C$ we have
\[
 -c_-=\lfloor\sigma y\rfloor\le\min(q,H),\qquad
 c_+\le\lceil(1-\sigma)x\rceil\le\min(p,V).
\]
In the second comparison $V=\lceil(1-\sigma)N\rceil$. These integer bounds also cover paths that never enter the rectangle.

Fix a realization of top degree $D_*$ and cost at most $k$. Let $U_{ij}$ be the logarithm of its degree and put
\[
 F_{ij}=U_{ij}-U_{i-1,j},\qquad G_{ij}=U_{ij}-U_{i,j-1},\qquad
 e_{ij}=\ind_{\{(i,j)\notin S\}} .
\]
Let $R$ be $U_{pq}$ less the sum of increments on steps arriving at internal cells. Thus $R$ includes the entry value and the shortfall of the last internal value from $U_{pq}$. For an empty segment $R=U_{pq}$. In either case $R\ge\log(1+|c|)$ by coordinate monotonicity and unit degree increments. Here $-q\le c\le p$. Since each absolute value occurs at most twice, Stirling's formula gives
\begin{equation}\label{entry}
                         \E R\ge\log B-O(1).
\end{equation}

Write $P_t=\Pr(\text{step }t\text{ is horizontal}\mid Y_t)$, a random variable. For $t=i+j$ put $w_{ij}=\Pr(Y_t=i)$ and let $P_{ij}$ be the corresponding conditional probability at $Y_t=i$. Omit zero-probability terms. The slack
\[
             s_{ij}=P_{ij}F_{ij}+(1-P_{ij})G_{ij}-e_{ij}h(P_{ij})
\]
is nonnegative. We use $\KL(u\Vert v)=u\log(u/v)+(1-u)\log((1-u)/(1-v))$, with the continuous convention at $u=0,1$. At paired cells $2^{-F_{ij}}+2^{-G_{ij}}=1$ and the slack equals binary relative entropy $\KL(P_{ij}\Vert 2^{-F_{ij}})$. At separated cells both increments are nonnegative.

Give a horizontal step cost $a_\lambda=-\log\lambda$ and a vertical one $d_\lambda=-\log(1-\lambda)$. Total cost is $Nh(\lambda)$. Conditional on $Y_t$, the mean cost equals $h(P_t)+\KL(P_t\Vert\lambda)$. A specific separated cell fixes the time and, for each word, at most one translation. Its expected cost is thus at most $h(\lambda)/B$, using the unconditional marginal of the step. Writing $C_{\rm out}$ for the cost of steps arriving outside the internal cells, we have
\begin{align}
 U_{pq}\ \ge\ &\E R+\sum_{i,j} w_{ij}s_{ij}+Nh(\lambda)-\E C_{\rm out}
       -k h(\lambda)/B \notag\\
       &\hspace{35mm}-\sum_{t=1}^N \E\KL(P_t\Vert\lambda). \label{account}
\end{align}
The cell sum is over internal cells. Indeed, let $C_{\rm sep}$ be the total step cost at separated arrivals. Telescoping the internal increments and conditioning on their positions gives the exact identity
\[
 U_{pq}=\E R+\sum_{i,j}w_{ij}s_{ij}+Nh(\lambda)
   -\E(C_{\rm out}+C_{\rm sep})
   -\sum_{i,j}w_{ij}e_{ij}\KL(P_{ij}\Vert\lambda).
\]
At a separated cell the entire increment is slack. The translation argument gives $\E C_{\rm sep}\le |S|h(\lambda)/B$. Extending the nonnegative divergence sum to all arrivals proves \eqref{account}, even with $|S|$ in place of $k$.

\subsection{The outside cost}
For $u_+=\max(u,0)$ put $f_s(u)=u_+/(1-s)+(-u)_+/s$. For $c>0$ the lower boundary removes the prefix before vertical step $c+1$. It contains $c$ vertical steps and on average $(c+1)H/(V+1)$ horizontal ones, by symmetry of the gaps between verticals. This includes $c=V$, interpreted as loss of the whole word. For $c<0$ interchange the axes. For $c=0$ both possible initial runs must be counted, contributing $H/(V+1)+V/(H+1)$ steps on average. Thus the mean prefix cost conditional on $c$ is at most $h(\lambda)f_\lambda(c)+O_A(1)$.

The endpoint is $(p+e,q-e)$, where $e=c-(p-H)$. For $e>0$ the upper boundary removes a suffix through the $e$th horizontal step counted backwards. It contains $e$ horizontal steps and on average $eV/(H+1)$ vertical ones. The other sign interchanges the axes. For $e=0$ no suffix is removed. This cost is at most $h(\lambda) f_\lambda(-e)$ on average. The translation range gives $-H\le c\le V$ and $-V\le e\le H$. If the removed pieces overlap, their sum remains an upper bound.

Replacing $\lambda$ by $\sigma$ and $p-H$ by $\Delta=p-\sigma N$ costs $O_A(1)$ since the parameter error is at most $1/N$. The average over $C$ may be replaced by the continuous uniform average on $[-\sigma y,(1-\sigma)x]$ at cost $O_A(1)$, by the Lipschitz bound and matching each integer to its subinterval of equal mass. Since $\Delta=(1-\sigma)x-\sigma y$, reflection about the midpoint interchanges $c$ and $\Delta-c$. Consequently
\[
 \E C_{\rm out}\le \frac{2h(\sigma)}W
       \int_{-\sigma y}^{(1-\sigma)x} f_\sigma(u)\,du+O_A(1)
 =h(\sigma)\frac{(1-\sigma)x^2+\sigma y^2}W+O_A(1).
\]
As $k=xy$ and $(1-\sigma)x^2+\sigma y^2+xy=W(x+y)$, we conclude
\begin{equation}\label{linear}
 Nh(\lambda)-\E C_{\rm out}-k h(\lambda)/B\ge\Psi-O_A(1).
\end{equation}
Here $B\ge W$ and $k/W=O_A(N)$ control the rounding errors.

\subsection{The entropy lost by conditioning}
\begin{lem}\label{l:costpath}
With $J=\min(B^2,N)$ we have
\[
             \sum_{t=1}^N\E\KL(P_t\Vert\lambda)
             \le \tfrac12\log(N/J)+O_A(1).
\]
\end{lem}
\begin{proof}
First suppose $t\le J$. Write $I=I_t$, $Z=I-t\lambda$ and $Y=I+c$. By exchangeability, $P_t-\lambda=\E(Z\mid Y)/t$. For an independent copy $I'$ and $f_u(I)=\ind_{\{u\in I+C\}}$, symmetrization gives
\[
 \E[Z\ind_{\{Y=u\}}]=\frac1{2B}\E[(I-I')(f_u(I)-f_u(I'))].
\]
Cauchy--Schwarz with weight $|f_u(I)-f_u(I')|$, of expectation at most $2B\Pr(Y=u)$, gives after division by $\Pr(Y=u)$ and summation
\[
 \E[(\E(Z\mid Y))^2]
 \le\frac{1}{2B}\E\left[(I-I')^2\sum_u|f_u(I)-f_u(I')|\right]
 \le\frac{\E|I-I'|^3}B .
\]
The last sum is the symmetric difference of two translated intervals.

Condition on the positions where the two words differ. Their difference signs there are uniform and balanced. They can be generated by a uniform perfect matching of those positions with independent fair orientations. Conditional on the matching, $I-I'$ is the sum of $l\le t$ independent signs from pairs crossing the cut at $t$. Its fourth moment is $3l^2-2l\le3t^2$. Therefore $\E|I-I'|^3=O(t^{3/2})$. The inequality $\ln v\le v-1$ gives
$\KL(P\Vert\lambda)\le (P-\lambda)^2/(\lambda(1-\lambda)\ln2)$.
The early sum is $O_A(\sqrt J/B)=O_A(1)$.

For $t>J$, conditioning also on $c$ decreases entropy. If $X_t$ denotes the $t$th step, the suffix $X_{t+1},\ldots,X_N$ determines $I_t$ because $H$ is fixed. Conditional on $I_t$, this suffix carries no further information about $X_t$. Thus the entropy of $X_t$ conditional on $(Y_t,c)$ equals its entropy conditional on the suffix. The reverse entropy chain rule thus gives
\[
 \sum_{t>J}\E h(P_t)\ge
 \log\binom NH-\E\log\binom J{I_J}
 \ge (N-J)h(\lambda)-\tfrac12\log(N/J)-O_A(1).
\]
For the last inequality apply Stirling at $H$ and use
$\binom Ji\lambda^i(1-\lambda)^{J-i}\ll_A J^{-1/2}$ at every $i$, with $\E I_J=J\lambda$. Since $\E\KL(P_t\Vert\lambda)=h(\lambda)-\E h(P_t)$, the result follows.
\end{proof}

Combining \eqref{account}, \eqref{linear}, and Lemma~\ref{l:costpath} yields
\begin{equation}\label{slack}
 U_{pq}\ge \Psi-\tfrac12\log(N/J)+\E R+\sum w_{ij}s_{ij}+\frac{(k-|S|)h(\lambda)}B-O_A(1).
\end{equation}
By \eqref{entry}, the last display gives $D_*\gg_A2^\Psi B\sqrt{J/N}$. Since $\sqrt{J/N}=\min(1,B/\sqrt N)$, $B\asymp_A b$ and $N\asymp_A q$, this proves the remaining direction of Theorem~\ref{t:rectangle}.

\begin{cor}
For $k\le Cq$ and $a_0=\log(N/p)$, $d_0=\log(N/q)$,
\[
       \log(g_0/g_k)=2\sqrt{a_0d_0 k}-\log(1+k)+O_{A,C}(1).
\]
\end{cor}
\begin{proof}
The tangent plane to the concave function $\U$ at $(p,q)$ bounds $\Psi$ by $\U(p,q)-2\sqrt{a_0d_0 k}$. For the reverse bound take $x=\sqrt{kd_0/a_0}$ and $y=\sqrt{ka_0/d_0}$. These are feasible for $q$ sufficiently large. Taylor's remainder is $O_A(k/q)$ by the Hessian bound along the segment. Apply \eqref{eq:main}, using $b^2\asymp 1+k$ and $b\ll_C\sqrt q$.
\end{proof}

\section{Stability of the two corner triangles}
Define $Q$ to consist of the internal cells with $\min(r,T-r)<L$, where $r=ai+dj$. The use of $T-r$ in this definition differs by a bounded displacement from the band used in the upper bound. This accounts for $O_A(B)$ cells.

\begin{thm}\label{t:shape}
For $0<k<pq$ under the hypotheses of Theorem~\ref{t:rectangle}, let a realization have cost at most $k$, separated set $S$, and top degree $D_*$. Put $M=1+\log(D_*/g_k)$. Then
\[
                        k-|S|\ll_A \sqrt k\,M,\qquad |S\triangle Q|\ll_A k^{5/6}M^{1/3}.
\]
In particular, for $k\to\infty$ and $\log(D_*/g_k)=o(\sqrt k)$, the difference is $o(k)$, including when $k=o(q^2)$.
\end{thm}

The first bound quantifies how much of the budget must appear as separations. The second locates them. Neither assigns positions to redundant equations of a presentation. For a square $Q$ is described by $i+j<\sqrt k$ or $2n-i-j<\sqrt k$.

\begin{proof}
The upper bound in Theorem~\ref{t:rectangle}, \eqref{entry} and \eqref{slack} give
\begin{equation}\label{sumsl}
 \E R\ll_A M+\log(B+1),\qquad \sum w_{ij}s_{ij}\ll_A M .
\end{equation}
In the same comparison, $h(\lambda)\gg_A1$ gives $k-|S|\ll_A BM$, proving the first assertion. Set $\delta=(M/B)^{1/3}$. Since $|S|+|Q|=O_A(B^2)$ we may assume $\delta<1/10$ and $B$ sufficiently large. In particular $\delta\ge B^{-1/3}$.

\paragraph{Interior estimates.}
In the reduced corners $\mathcal C=\{\min(r,T-r)\le(1-2\delta)L\}$, restricted to internal cells, $\min(t,N-t)\ll_A B$ for $t=i+j$. The hypergeometric variance satisfies $\operatorname{Var}(I_t)\le\min(t,N-t)$. The interval $i-C$ contains all integers within $c_A\delta B$ of $\lambda t$ for some $c_A>0$. Indeed in the lower corner,
\[
 -(1-2\delta)\sigma y\le i-\sigma t\le(1-2\delta)(1-\sigma)x .
\]
For the upper corner replace $(i,j)$ by $(p-i,q-j)$. Its offset is $\Delta-(i-\sigma t)$, where $\Delta=(1-\sigma)x-\sigma y$. Reflection about $\Delta/2$ interchanges the endpoints of the continuous translation interval. Both $\sigma y$ and $(1-\sigma)x$ are comparable to $B$ and rounding moves the endpoints by $O(1)$. Chebyshev's inequality gives $\Pr(I_t\notin i-C)\ll_A1/(\delta^2B)=o(1)$. The word conditioned on $Y_t=i$ is the word conditioned on $I_t\in i-C$, since there is just one compatible translation. Hence
\begin{equation}\label{in}
 w_{ij}\ge 1/(2B),\quad |P_{ij}-\sigma|\ll_A1/(\delta^2B),\quad
 \sum_{\mathcal C}s_{ij}\ll_A BM .
\end{equation}

At paired cells, $s_{ij}=\KL(P_{ij}\Vert 2^{-F_{ij}})$ with $2^{-G_{ij}}=1-2^{-F_{ij}}$. For conditional probabilities in a compact subinterval of $(0,1)$, near the minimum the divergence bounds the squared parameter difference from below and the logarithms are Lipschitz. Away from the minimum the divergence is bounded below by a positive constant and controls $F_{ij}+G_{ij}$ up to an additive constant by its defining formula. At separated cells the slack directly controls the sum. Therefore
\begin{equation}\label{inside}
 |F_{ij}-ae_{ij}|+|G_{ij}-de_{ij}|
      \ll_A \sqrt{s_{ij}}+s_{ij}+1/(\delta^2B)\qquad ((i,j)\in\mathcal C).
\end{equation}

\paragraph{Boundary estimates.}
For every integer $0\le n\le(1-\delta)x$ we claim
\begin{equation}\label{boundary}
 U_{n,0}+U_{p,q}-U_{p-n,q}\ll_A (M+\log(B+1))/\delta ,
\end{equation}
and the corresponding estimate holds for the other coordinate up to $(1-\delta)y$.
For the first term take the largest $\lfloor c'_A\delta B\rfloor$ translations, with $c'_A$ sufficiently small. The vertical coordinate at time $n$ has conditional mean $(1-\lambda)n-c\le-c''_A\delta B$ and variance $O_A(B)$. With total probability at least a constant times $\delta$ it is negative. Then the first internal entry occurs after $n$ and its predecessor has horizontal coordinate at least $n$, if entry occurs. In either case $R\ge U_{n,0}$. For the second term take the smallest $\lfloor c'_A\delta B\rfloor$ translations. At time $N-n$ the expected vertical excess over $q$ is $(p-H)-c-(1-\lambda)n$. For these translations it is at least a constant times $\delta B$, since $p-H=\Delta+O(1)$. The variance is again $O_A(B)$. When this coordinate exceeds $q$, the last internal arrival has horizontal coordinate at most $p-n$, if present. Apply \eqref{sumsl} to each event. Interchanging the two coordinates changes the rounded translation endpoints by at most a constant and proves the other estimates.

\paragraph{A discrete identity.}
For $\Delta_\nu^- f(z)=f(z)-f(z-e_\nu)$ and $\Delta_\nu^+ f(z)=f(z+e_\nu)-f(z)$, where $e_\nu$ are unit coordinate vectors, summation by parts and commutation of forward differences give
\begin{equation}\label{curl}
          \sum_{\Z^2}(\Delta_1^- f\,\Delta_2^+\phi
                    -\Delta_2^- f\,\Delta_1^+\phi)=0
\end{equation}
when $f$ has finite support. In fact, after moving the backward differences onto $\phi$, the two terms are the negatives of the same mixed forward difference. They cancel in the displayed subtraction.

Choose a smooth cutoff $\eta$ between zero and one, equal to one up to $1-4\delta$ and zero from $1-3\delta$ onwards, with derivatives of orders $j=1,2$ bounded by $C_j\delta^{-j}$. In the lower corner use $f=U$ on the rectangle, extended by zero, and $\phi=i\eta(r/L)$. In the upper corner use $f=U-U_{pq}$ on the rectangle, extended by zero, and $\phi=(i-p)\eta((T-r)/L)$. With $z=r$ or $T-r$ respectively,
\[
                 a\partial_j\phi-d\partial_i\phi=-d\eta(z/L).
\]
Thus an identity involving both coordinate differences detects the number of paired cells with one sign.

On points relevant to \eqref{curl} let $w=|\Delta_1^+\phi|+|\Delta_2^+\phi|$. Then
\[
             \max w\ll_A1/\delta,\qquad
             \sum w\ll_A B^2,\qquad
             \sum w^2\ll_A B^2/\delta .
\]
Indeed there are $O_A(B^2)$ relevant points. Only $O_A(\delta B^2)$ lie in the transition strip enlarged by one step, by counting columns. On each boundary the corresponding counts are $O_A(B)$ and $O_A(\delta B)$, so the boundary sum of $w$ is $O_A(B)$. As $\delta L$ tends to infinity, all internal points contributing belong to $\mathcal C$. For the lower cutoff the only noninternal contributions come from $i=0$ or $j=0$. Each backward difference there is bounded in absolute value by the corresponding axis value, by monotonicity. For the upper cutoff the only such contributions occur at $i=p+1$ or $j=q+1$. The nonzero backward difference is then a deficit $U_{pq}-U_{p,j}$ or $U_{pq}-U_{i,q}$. In either case the distance along the relevant side from its corner is at most $(1-3\delta)x+O_A(1)$ or $(1-3\delta)y+O_A(1)$. The margin $\delta L$ absorbs these shifts. Thus \eqref{boundary} and the boundary sum of $w$ give a total contribution $O_A(B(M+\log(B+1))/\delta)$.

In the interior substitute $ae_{ij},de_{ij}$ for the two backward differences. By \eqref{in}, \eqref{inside} and Cauchy--Schwarz the error is bounded by a constant times
\[
                   B\sqrt{BM/\delta}+BM/\delta+B/\delta^2 .
\]
Replacing the forward differences of $\phi$ by derivatives costs $O_A(B/\delta^2)$ more by Taylor's formula, since the second derivatives are $O_A(1/(B\delta^2))$. All errors are $O_A(\delta B^2)$ by $M=\delta^3B\ge1$ and $\log(B+1)\ll B^{1/3}$. Equation~\eqref{curl} therefore implies $d\sum e_{ij}\eta(z/L)\ll_A\delta B^2$ in either corner.

The triangles have total area $xy=k$. Counting columns gives $|Q|=k+O_A(B)$. Discarding the strips above $(1-4\delta)L$ in the two corner coordinates costs $O_A(\delta B^2)$ cells. Hence $|Q\setminus S|\ll_A\delta B^2$. The same follows for $|S\setminus Q|$ from $|S|\le k$. Finally $\delta B^2=B^{5/3}M^{1/3}\asymp_A k^{5/6}M^{1/3}$.
\end{proof}

\section{Degrees throughout the grid}\label{sec:profile}

A small symmetric difference between sets of separated cells does not by itself determine the degrees. The values on the axes are also a choice. We now determine the possible logarithmic degrees, up to a sublinear error, throughout a near-optimal grid. The two extreme profiles are attained by realizations with \emph{the same} set of separated cells.

\subsection{Two explicit envelopes}
Keep $0<k<pq$ and the parameters of \eqref{scales}. In the real rectangle let $o=(0,0)$, $t_*=(p,q)$, $z=(i,j)$, $r(z)=ai+dj$ and
\[
 J_0=[(x,0),(0,y)],\qquad v=(p-x,q-y),\qquad
 J_1=J_0+v=t_*-J_0 .
\]
Here brackets denote a straight segment. Both coordinates of $v$ are positive. Write $\U(z)=\U(i,j)$ and set
\begin{align}
 E_-(z)&=\begin{cases}
 0&r(z)\le L,\\
 \max_{\xi\in J_0,\ \xi\le z}\U(z-\xi)&L\le r(z)\le T-L,\\
 \Psi&r(z)\ge T-L,
 \end{cases}\label{envelope}\\
 E_+(z)&=\Psi-E_-(t_*-z).\notag
\end{align}
The displayed cases agree on their boundaries. Indeed $\U(w)\le r(w)$ for $w\ge0$, with equality precisely on the ray generated by $v$, including zero. This follows by the binary relative entropy inequality at $\sigma$. Each point in $J_1$ is a translate of a point in $J_0$ by $v$, and $\U(v)=\Psi$. Both envelopes are nondecreasing in each coordinate. In the band the feasible set for the lower envelope grows with $z$ and $\U$ is nondecreasing in each argument. Reflection gives the assertion for the upper envelope. In the closed band $L\le r(z)\le T-L$ one has
\[
 E_-(z)\le r(z)-L\le E_+(z),\qquad
 E_+(z)=\Psi-\max_{\zeta\in J_1,\ \zeta\ge z}\U(\zeta-z).
\]
Either inequality becomes equality precisely on the parallelogram
$\mathcal P=\{\xi+\lambda v:\xi\in J_0,\ 0\le\lambda\le1\}$.
On the two remaining corner triangles both envelopes agree as well.

\begin{center}
\begin{tikzpicture}[x=0.46cm,y=0.46cm]
\definecolor{warm}{HTML}{FAEBD9}
\fill[warm] (0,0) rectangle (10,10);
\fill[teal!11] (0,4)--(4,0)--(10,6)--(6,10)--cycle;
\fill[teal!65] (0,0)--(4,0)--(0,4)--cycle;
\fill[teal!65] (10,10)--(10,6)--(6,10)--cycle;
\draw[ink,thin] (0,0) rectangle (10,10);
\draw[teal,thick] (0,4)--(4,0) (10,6)--(6,10);
\draw[teal,dashed] (0,4)--(6,10) (4,0)--(10,6);
\draw[ink,->,thick] (2,2)--(8,8);
\node[above left,ink] at (5,5) {$v$};
\node[ink] at (1.15,1.15) {$0$};
\node[ink] at (8.85,8.85) {$\Psi$};
\node[ink,rotate=-45] at (1.22,4.0) {\small $J_0$};
\node[ink,rotate=-45] at (8.78,6.0) {\small $J_1$};
\node[below] at (0,0) {\small $o$};
\node[below] at (10,0) {\small $(p,0)$};
\node[above] at (10,10) {\small $t_*$};
\fill[teal!65] (12.1,8.6) rectangle (12.8,9.3);
\fill[teal!11,draw=teal] (12.1,5.6) rectangle (12.8,6.3);
\fill[warm,draw=orange!60!black] (12.1,2.6) rectangle (12.8,3.3);
\node[anchor=west,align=left,text width=7.1cm,ink,font=\small] at (13.1,8.9)
{In the two corner triangles the leading log degree is constant.};
\node[anchor=west,align=left,text width=7.1cm,ink,font=\small] at (13.1,5.9)
{On the central parallelogram the two envelopes equal $r(z)-L$.};
\node[anchor=west,align=left,text width=7.1cm,ink,font=\small] at (13.1,2.9)
{In the two lateral triangles the envelopes differ. The axes can change the leading profile.};
\end{tikzpicture}
\par\smallskip
{\small\textbf{Figure 1.} The square case with $\sqrt{k}=2n/5$. The diagram describes the continuous envelopes.}
\end{center}

\begin{thm}[Pointwise range and simultaneous attainability]\label{t:profile}
Assume $0<k<pq$ and $1\le q\le p\le Aq$. Given a realization of cost at most $k$, put
\[
 m=|S\setminus Q|,\qquad
 \omega_N(u)=u\log(2+N/u)\quad(u>0),\qquad
 M=1+\log(D_*/g_k).
\]
Here $D_*$ is the top degree. For every vertex $z$ with logarithmic degree $U_z$,
\begin{equation}\label{range}
 E_-(z)-C_A\omega_N(\sqrt{m+1})\le U_z\le
 E_+(z)+C_A\big(M+\omega_N(\sqrt{m+1})\big).
\end{equation}
Conversely, for each real $0\le s\le\Psi$ there is a realization with cost at most $k$ and $D_*\le C_Ag_k$ such that, simultaneously at all vertices,
\begin{equation}\label{att}
           U_z=\max\{E_-(z),E_+(z)-s\}+O_A(\log(N+1)).
\end{equation}
All these realizations may use the same pairing, and if $L>a+d$ they may also have exactly the same top degree.
\end{thm}

For $k\to\infty$ and $\log(D_*/g_k)=o(\sqrt k)$, Theorem~\ref{t:shape} gives $m=o(k)$. Hence the error in \eqref{range} is $o(N)$ uniformly. If $p/q$ and $k/(pq)$ tend to fixed limits with the latter strictly between zero and one, the normalized envelopes give the full range of possible limiting values of $U_z/N$ at each fixed relative position. Indeed, the intercepts vary continuously by uniqueness of the maximizer after rescaling, and \eqref{att} fills every intermediate value at a prescribed vertex. The asymptotic range concerns one vertex at a time. It does not assert that values can be prescribed independently at several vertices.

\begin{ex}
If $p=q=n$ is even and $k=n^2/4$, then $\Psi=n$. At $(n,0)$ the two envelopes are $0$ and $n$. Thus two constant-factor minimizers with identical pairings can have degrees at this vertex differing by a factor $2^{n-O(\log n)}$. At $(n/2,n/2)$ the two envelopes both give $n/2$.
\end{ex}

\subsection{A local estimate with no aspect-ratio assumption}
\begin{lem}\label{l:local}
Let $u\le w$ be integer vertices, with $w-u=(l_1,l_2)$. If at most $m$ cells strictly above the two lower coordinate sides of this subrectangle are separated, then
\[
              U_w-U_u\ge\U(w-u)-O\big(\omega_N(\sqrt{m+1})\big).
\]
\end{lem}
\begin{proof}
Put $b=\lceil\sqrt{m+1}\rceil$. If $\min(l_1,l_2)\le b$, then $\U(l_1,l_2)\ll \omega_N(b)$ directly from the entropy formula. Otherwise take a uniform word with $l_1-b$ horizontal and $l_2-b$ vertical steps. Independently translate its starting point to $u+(j,b+1-j)$ for $j$ uniform in $\{1,\ldots,b\}$. Every step arrives in the interior relative to the lower sides. All paths stay between $u$ and $w$.

At a paired arrival the conditional expected log increment is at least the binary entropy of the step given its position, by the same relative entropy identity as in Section~\ref{sec:lower}. At a separated arrival use zero, losing at most one bit. A fixed cell determines the step number since all starting points have the same coordinate sum. For each word it determines at most one translation. The total expected loss is at most $m/b$.

Conditioning additionally on the translation and the suffix after the step can only reduce the entropy. The suffix and the translation already determine the arrival point, since they determine the endpoint and the remaining displacement. By the reverse chain rule and monotonicity at both ends,
\[
                 U_w-U_u\ge
          \log\binom{l_1+l_2-2b}{l_1-b}-m/b.
\]
We use the elementary inequalities
\[
 \U(a',d')-\log(a'+d'+1)\le\log\binom{a'+d'}{a'}\le\U(a',d')
\]
for integer arguments, obtained by evaluating the largest binomial probability at parameter $a'/(a'+d')$, with the origin handled separately. Decreasing either coordinate by at most $b$ changes $\U$ by $O(\omega_N(b))$, by integrating its partial derivative, bounded by $\log(1+N/t)$ at coordinate $t>0$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of \eqref{range}]
In the closed band choose an optimizer $\xi$ in \eqref{envelope}. The rectangle from $\lceil\xi\rceil$ to $z$ lies in the band, so its separated internal cells are among the $m$ exceptions. Apply Lemma~\ref{l:local}, using $U_{\lceil\xi\rceil}\ge0$. Coordinatewise rounding costs $O(\log(N+1))$ by the derivative estimate. For the upper bound use an optimizing $\zeta\in J_1$ and the rectangle from $z$ to $\lfloor\zeta\rfloor$. Subtract the resulting lower bound from $U_{t_*}\le\Psi+O_A(M+\log(N+1))$, by Theorem~\ref{t:rectangle}.

For a point in the upper triangle choose $\zeta\in J_1$ below it. The segment from $\zeta-v$ to $\zeta$ spans the full entropy $\Psi$. Round its lower endpoint up and its upper endpoint down and apply the lemma. If one rounded coordinate reverses their order then a coordinate of $v$ is less than two and $\Psi=O(\log(N+1))$, giving the bound directly. In the lower triangle use a point $\xi\in J_0$ above the given point and argue with the segment from $\xi$ to $\xi+v$. The other inequalities in the two corners follow from monotonicity.
\end{proof}

\subsection{Realizing both envelopes}
The next observation explains why changing the axes suffices. For $w\le z$ in the closed band,
\begin{equation}\label{transport}
                  E_+(w)+\U(z-w)\le E_+(z).
\end{equation}
Indeed, use the maximizing $\zeta$ for $z$ also at $w$ and apply superadditivity of $\U$, which follows from concavity and homogeneity.

\begin{lem}\label{l:axis}
For each $z$ in the closed band outside $\mathcal P$, there is an axis point $w\le z$ with $r(w)>L$ and equality in \eqref{transport}.
\end{lem}
\begin{proof}
Suppose $(1-\sigma)i-\sigma j>(1-\sigma)x$. This is the lateral triangle adjoining the horizontal axis. The other one follows by interchanging coordinates. Set $A_1=p-i$ and $A_2=q-y-j$. Since $(p-x)/(q-y)=\sigma/(1-\sigma)$, we have $A_2>0$ and $A_1/A_2<\sigma/(1-\sigma)$. Then $\zeta=(p,q-y)$ maximizes $\U(\zeta-z)$ on $J_1$ subject to $\zeta\ge z$. To see this, moving left along $J_1$ replaces $(A_1,A_2)$ by $(A_1-u,A_2+au/d)$. The entropy is nonincreasing because its horizontal derivative is at least $a$ and its vertical derivative at most $d$ throughout. This also covers $A_1=0$ by continuity.

Extend the segment backwards from $\zeta$ through $z$ to
\[
                      w=\big(p-A_1(q-y)/A_2,0\big).
\]
Its first coordinate exceeds $x$ and is at most $i$. The same optimizer serves at $w$ by the same ratio test. Homogeneity gives $\U(\zeta-w)=\U(\zeta-z)+\U(z-w)$, proving the assertion.
\end{proof}

\begin{proof}[Proof of \eqref{att}]
Take the paired band of the upper construction in Section~\ref{sec:rect}, with $L\le r\le T-L+a+d$. For every axis vertex $w$ keep the value $1+w_1+w_2$ in \eqref{pascal} and add
\[
                 b_w=\ind_{\{r(w)>L\}}
           \left\lfloor\frac{2^{E_+(w)-s}}{(N+1)^K}\right\rfloor ,
\]
where $K$ is a sufficiently large constant depending only on the aspect bound. The added amounts are nondecreasing along each axis. Use the same sum and maximum rules in the interior. All weights are strictly increasing along covers. Apply Theorem~\ref{t:cost}, multiplying all weights by the fixed constant $L(2)$ from the tree-count construction. In this paragraph we estimate the weights before multiplication, which changes logarithmic degrees by $O(1)$.

\paragraph{The contribution of the axes.}
The original and modified recursions coincide below the band. Within the paired band the difference is a sum of contributions from axis points. For a fixed $w\le z$ the coefficient of $b_w$ is at most the number of monotone paths from $w$ to $z$, hence at most $2^{\U(z-w)}$. Every axis point with a positive addition lies at height between $L$ and $T-L$, since $\max(ap,dq)\le T-L$. Thus for $z$ in the closed band the added weight is at most
\[
                       (N+1)^{1-K}\,2^{E_+(z)-s}
\]
by \eqref{transport}. At a paired cell just above the closed band, truncate the displacement from $w$ to $z$ at height $T-L$. This shortens it by $O_A(1)$ in each coordinate, changing the entropy by at most $C_A\log(N+1)$. Here $E_+(z)=\Psi$. Taking $K>C_A+3$ bounds the increase at every paired cell and on the axes by $2^\Psi/(N+1)$. Above the paired band the maximum rule cannot increase this uniform bound on the difference. Since $2^\Psi/(N+1)\ll_A g_k$, the modified realization is a constant-factor minimizer.

\paragraph{The unmodified weights.}
At a point $z$ in the closed band, expand the ordinary Pascal recursion down to the axes or the first predecessors below $L$. Every terminal weight in this unmodified recursion is at most $N+1$. If a terminal point $w$ is at or above $L$, it dominates a point of $J_0$, so $\U(z-w)\le E_-(z)$. Otherwise it is below $L$ by at most $\max(a,d)$, and moving it toward $z$ to $J_0$ costs $O_A(\log(N+1))$ in entropy. There are at most $(N+1)^2$ possible terminal points. Counting paths shows that the unmodified log weight is at most $E_-(z)+O_A(\log(N+1))$. This and the preceding estimate give the required upper bound in \eqref{att} in the band.

\paragraph{Matching lower bounds.}
The constructed separated set is a subset of $Q$. Thus \eqref{range} applies with $m=0$ and $M=O_A(1)$, proving the lower bound from $E_-$ throughout and both required bounds wherever the two envelopes coincide. In a lateral triangle choose $w$ as in Lemma~\ref{l:axis}. Round its nonzero coordinate up to get $w'\le z$. The modified log weight there is at least $E_+(w)-s-K\log(N+1)$ since $1+\lfloor u\rfloor\ge u$. The rectangle from $w'$ to $z$ lies in the band. Apply Lemma~\ref{l:local} with no separations and use $\U(z-w')=\U(z-w)+O(\log(N+1))$. Equality in \eqref{transport} gives the second lower bound, $E_+(z)-s-O_A(\log(N+1))$. This proves \eqref{att}.

Finally, if $L>a+d$ the top is separated. Before scaling, increase its weight alone to the top weight used for $s=0$, which dominates the others by monotonicity of the recursion. No paired equality is changed, and the log estimate at the top still holds since both envelopes equal $\Psi$ there. The common scaling thus gives equality of the actual top degrees.
\end{proof}

\begin{cor}[Exponentially many degree assignments]\label{c:exponential}
For even $n\ge6$ and $k=n^2/4$, one pairing on $G_{n,n}$ allows at least $2^n+1$ degrees at $(n,0)$ with fixed center degree and fixed top degree $O(g_k)$.
\end{cor}
\begin{proof}
Use the band of Section~\ref{sec:rect} and let $V$ be the original relaxed top weight for that band. Increase the axial weight at $(n,0)$ by any integer $j$ from $0$ to $2^n$. Only vertices with first coordinate $n$ can be affected. At each subsequent step along this column the other predecessor is unchanged. For either recursion the increase lies between $0$ and $j$. The top is separated since $n/2>2$. Set its weight to $V+2^n$ in every case and apply the common scaling of Theorem~\ref{t:cost}. We have $V\ll g_k$ by the band estimate and $2^n\ll g_k$ by \eqref{square}. The scaled degrees at $(n,0)$ are $L(2)(n+1+j)$ and the center is unaffected. The common top need not be exactly optimal.
\end{proof}

\paragraph{A common top in small squares.}
Here is a direct evaluation of the construction in Corollary~\ref{c:exponential}. Put $h=n/2$ and use the minimum axis values in \eqref{pascal}. Separate exactly the internal cells with $i+j<h$ or $i+j>2n-h+2$. Each corner contributes $\binom{h-1}{2}$ cells. At the center let the resulting unscaled weight be $W_c$ and at the top let it be $V$. Since $L(2)=5$, the center degree is $5W_c$ and the common top degree is $5(V+2^n)$.
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$n$ & $k$ & Relations & $W_c$ & $V$ & Common top & Degrees at $(n,0)$\\\midrule
6 & 9 & 2 & 44 & $1\,129$ & $5\,965$ & 65\\
8 & 16 & 6 & 122 & $6\,668$ & $34\,620$ & 257\\
10 & 25 & 12 & 312 & $34\,609$ & $178\,165$ & $1\,025$\\\bottomrule
\end{tabular}
\end{center}
The last column counts distinct values. For example, when $n=10$ they are $5(11+j)$ for $0\le j\le1024$. In this case only the last column of the grid needs to be updated as $j$ varies. These are counts within one explicit family, with no assertion of optimality of the displayed top degrees.

\clearpage
\section{Further questions}
Is $\Gamma(D)=\ell(D)$ for large $D$? On grids, is the exponent $5/6$ in Theorem~\ref{t:shape} sharp? Can the number of degree profiles at the exact minimum grow exponentially with the side length for squares with $k=n^2/4$? Proposition~\ref{ex:two} shows finite nonuniqueness, and Corollary~\ref{c:exponential} allows a constant factor in the top degree. Even in the square, determining a limiting prefactor when $k\sim cq$ would refine \eqref{square}. Thin grids require a different estimate. For $q=1$, $k=0$, the relaxed formula is quadratic in $p$ while $2^\Psi$ is linear.

\paragraph{Finite checks.}
Omitting the subtraction in \eqref{avoid} gives the following thresholds.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}\toprule
$D$ & 2 & 4 & 8 & 16 & 32 & 64 & 128 & 1024\\ \midrule
$\ell(D)$ & 2 & 4 & 5 & 7 & 8 & 9 & 10 & 13\\
$L(D)$ & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 14\\ \bottomrule
\end{tabular}
\end{center}
For reproducibility, take $u_1=1$ and use
\[
       2u_j=\sum_{i=1}^{j-1}u_i u_{j-i}
                 +\begin{cases}u_{j/2}&j\ \text{even},\\0&j\ \text{odd}\end{cases}
           \qquad (2\le j\le14).
\]
The two rows of the table are the first indices at which the cumulative count reaches $D$ and the single count reaches $D+1$, respectively.

\end{document}